\documentclass[11pt]{article}
\usepackage[margin=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\norm}[1]{\left\|#1\right\|}
\title{The Cost of an Unknown Polynomial Baseline in Positive Relaxation-Mode Discrimination}
\author{Lin Tao\\Independent Researcher, Shanghai, China\\ORCID: \href{https://orcid.org/0009-0004-1291-515X}{0009-0004-1291-515X}}
\date{J374-A, Revision 1\quad December 27, 2026}
\begin{document}
\maketitle
\begin{abstract}
We quantify the information cost of an independently unknown polynomial readout baseline when certifying an additional positive relaxation mode from finitely many actual scalar decay readings. With rates in a fixed strictly positive compact band, distinguish at most $K$ modes from $K+1$ modes with a fixed weight floor and adjacent rate gaps at least $\Delta$. If the nuisance has degree at most $r-1$ ($r=0$ means no nuisance), exactly $2K+r+1$ real time tags suffice and are necessary even for arbitrary deterministic adaptive exact policies. On a short physical horizon $T$, the optimal absolute discrimination scale is $\Theta(T^{2K+r}\Delta^{2K})$, uniformly in the joint limit including collisions much smaller than every power of $T$. A single legal adversarial pair achieves this discrepancy throughout the entire window, not merely on a selected grid. Under independent calibrated additive Gaussian errors of variance $\sigma^2$, the hard trial cost is $\Theta(\max\{1,\sigma^2 T^{-4K-2r}\Delta^{-4K}\log(1/\alpha)\})$, also against randomized adaptive timing. The proof combines an exact drift-annihilating nonnegative spectral polynomial on the physical time grid, positive generalized quadrature for arbitrarily clustered times, and a weighted ordinary Gaussian quadrature with a collision-retaining Hermite remainder. These results are an information boundary for the specified positive effective relaxation model, not a reconstruction theorem for generic microscopic scattering or an apparatus model.
\end{abstract}

\section{Introduction}
A finite decay trace can be consistent with fewer relaxation modes than actually contribute to it. Positivity of the exponential weights makes this question physically meaningful, but does not make a multiexponential fit well conditioned. Independent baseline calibration is particularly important on short observation windows where slowly changing nuisance functions can reproduce the lowest Taylor coefficients of a decay.

Positive quadrature matching finitely many real kernels is well established, including generalized Gaussian quadratures for complete Chebyshev systems \cite{ma,huybrechs}. Moment Hankel matrices and atomic extremizers are not new tools for counting modes. Positive source-number resolution under complex Fourier measurements is addressed by Liu, He and Ammari \cite{liu}; near-colliding source recovery for Fourier data is also studied by Batenkov, Goldman and Yomdin \cite{batenkov}. Neither Fourier-source recovery nor quadrature existence alone specifies the information cost of an independently unknown polynomial readout term over the actual finite real time window.

Our previous programme T166/J374 considered one-versus-two and two-versus-three positive relaxation-mode aliases on a calibrated grid. A determinant witness there vanishes as the sixth power of a tight three-node cluster. It establishes exact distinguishability but does not itself give the optimal maximum-entry discrimination scale. The formally published T150 Revision 3~\cite{taoT150} derived a collision-uniform precision law in a different interface, with an independently calibrated oscillator-weighted mass and a causal sine response, rather than an unknown polynomial baseline.

Here we ask a decision question, not pointwise fitting of all rates: which actual time readings, noise tolerance and trial budget are necessary and sufficient to distinguish a fixed count bound from one more positive separated mode? We derive all three in one model. Each extra unknown baseline coefficient costs exactly one deterministic exact tag and one power of the observation horizon in the sharp precision order. The assertions do not require differentiating noisy readings or assuming that a deterministic experimental schedule is nonadaptive.

\section{Model and main result}
Fix integers $K\ge1$, $r\ge0$, a positive compact rate interval $I=[a,b]$, $0<a<b$, and $0<w_*\le1/(K+1)$. Consider the actual scalar response
\begin{equation}\label{signal}
 Y_{\mu,P}(t)=P(t)+\int_I e^{-tx}\mu(\dd x),\qquad 0\le t\le T,\quad T>0,
\end{equation}
where $\mu$ is a nonnegative finite atomic measure and $P$ is a real polynomial of degree at most $r-1$, with $P=0$ for $r=0$. Its coefficients are fixed within each world but may differ between worlds. The spectral mass is not independently calibrated (a constant positive gain can be absorbed in the weights). For fixed finite prior caps use
\begin{equation}\label{caps}
 M=4(b/a)^r,\qquad
 B=(1+M)\sum_{j=0}^{r-1}(2b)^j/j!,
\end{equation}
and require $\mu(I)\le M$ and $\norm{P}_{\mathrm{coeff},1}\le B$ in both classes. These generous explicit caps ensure the adverse comparators remain legal; the upper decision bound requires no such generosity. The sum is empty at $r=0$. The null $\mathcal N_K$ allows at most $K$ distinct atoms, including zero measure. Its weights and spacings have no positive floor. The alternative $\mathcal A_{K+1,\Delta}$ has exactly $K+1$ distinct ordered atoms, each weight at least $w_*$, adjacent rate gaps at least $\Delta$, where $0<\Delta\le (b-a)/K$. It is nonempty since equal weights at $a+i\Delta$ for $i=0,\ldots,K$ are legal.

Each spectrum is physically consistent with an effective finite-dimensional positive self-adjoint dissipative relaxation generator $L=\operatorname{diag}(x_i)$ and $v_i=\sqrt{w_i}$: the spectral part is $\langle v,e^{-tL}v\rangle$, with $\norm v^2=\mu(I)$. No assertion is made that every such model is realized by a specified microscopic elastic cross section. The polynomial represents independently uncertain readout drift, not arbitrary interacting physical dynamics.

Put $n=2K+r$ and $S=T^n\Delta^{2K}$. A deterministic exact policy chooses time tags from prior scalar replies and may stop, without a continuity restriction. In the deterministic-error contract a reported observation is within $\delta$ of its true scalar, with no stochastic assumption. In the Gaussian contract each individual measurement at its chosen time instead has an independent additive Gaussian error of known variance $\sigma^2>0$, fresh conditionally on the history. A randomized adaptive policy has a deterministic hard upper bound on its total number of individual readings, possibly repeating tags.

\begin{theorem}[Exact count, precision and trial cost]\label{main}
There exist constants $c,C,T_0>0$ depending only on $K,r,a,b,w_*$ such that for all $0<T\le T_0$ and feasible $\Delta>0$:
\begin{enumerate}
\item Every $n+1$ distinct tags distinguish the classes exactly. Every deterministic adaptive policy with at most $n$ tags admits an identical exact transcript in a legal null and alternative. Therefore $n+1$ is the minimum deterministic exact cardinality.
\item On the physical grid $\{jh:0\le j\le n\}$, $h=T/n$, the minimum cross-class maximum-entry distance is at least $cS$. There is a single legal cross-class pair with difference bounded by $CS$ throughout the entire window. Thus $\delta<cS/2$ suffices, whereas $\delta\ge CS/2$ precludes uniform bounded-error distinction even for an arbitrary number of adaptive tags.
\item For Gaussian errors and $0<\alpha\le1/4$ the optimal hard trial count for both error probabilities at most $\alpha$ obeys
\begin{equation}\label{cost}
 N_*\asymp \max\{1,\sigma^2S^{-2}\log(1/\alpha)\}.
\end{equation}
The converse allows arbitrary measurable randomized adaptive timing.
\end{enumerate}
The comparisons are orders uniform in $T,\Delta,\sigma,\alpha$, not exact prefactors. The exact deterministic tag threshold holds on every finite positive horizon when the caps on mass and polynomial coefficients are removed.
\end{theorem}

\section{The exact threshold}
A basic zero-count fact is useful. A nonzero sum of $L$ exponentials with distinct real rates has at most $L-1$ zeros counted with multiplicity. Divide by the first exponential, differentiate the constant plus $L-1$ exponential terms, and apply induction and Rolle with multiplicities (a multiple zero contributes its multiplicity minus one to the derivative). The base $L=1$ is nowhere zero. This proof on an interval containing any finite selected zero set proves the count on that interval.

A cross-class signal difference has at most $2K+1$ different exponential terms and at least one nonzero term, since $K+1$ distinct positive alternative modes cannot all occur in the null. Taking $r$ time derivatives kills the polynomial and retains every nonzero exponential term, because rates are positive. If its original difference vanished at $n+1$ distinct times, Rolle $r$ times would imply at least $2K+1$ distinct zeros of the exponential derivative, contradicting the zero count. This proves the exact upper threshold, on every finite horizon and every menu of that size.

\subsection{Exact aliases below the threshold}
Fix once the mass-one alternative
\begin{equation}\label{cluster}
 \mu_A=\frac{1}{K+1}\sum_{i=0}^K\delta_{a+i\Delta},\qquad P_A=0.
\end{equation}
Run the deterministic policy on this alternative's exact signal. Sort its distinct times and pad them if necessary to a list of $n$ distinct times $0\le t_0<\cdots<t_{n-1}\le T$. We construct one fixed legal null identical at those times.

For $j=0,\ldots,2K-1$ put $\ell=r+j$ and form the normalized time divided-difference rows
\begin{equation}\label{rows}
 q_j(x)=(-1)^\ell\ell! x^{-r}[t_0,\ldots,t_\ell]e^{-tx}
       =x^j\mathbb E e^{-xZ_\ell}.
\end{equation}
Brackets denote ordinary divided differences in time. The second equality follows from the Hermite--Genocchi formula expressing this difference as the integral of the $\ell$th derivative over the simplex $s_i\ge0$, $\sum s_i=1$, of volume $1/\ell!$, with $Z_\ell=\sum s_i t_i$. The expectation refers to its normalized volume; for $\ell=0$, $Z_0=t_0$. The identity holds for every positive rate and $Z_\ell\in[0,T]$.

Here is an exact Chebyshev property with no tag-spacing prior. Multiply any nonzero combination of a prefix $q_0,\ldots,q_m$ by $x^r$. The resulting sum of at most $r+m+1$ distinct exponentials in $x$ is not identically zero: the last exponent in the highest nonzero divided-difference row has nonzero coefficient and cannot occur in any preceding row. Each row before multiplication by $x^{-r}$ has its first $r$ Taylor coefficients at $x=0$ equal to zero, as the associated time divided differences of time polynomials of degree less than $r$ vanish. Thus at least $r$ zeros counted with multiplicity occur at zero. The exponential zero-count gives at most $r+m$ in total on $[0,b]$, and $0<a$ implies at most $m$ on $I$. This verifies the extended complete Chebyshev property for every prefix, including multiple zeros at either endpoint and arbitrarily clustered time tags. For $r=0$ no zero at zero is required.

\subsection{Positive quadrature for the actual rows}
Put $\nu=x^r\mu_A$. We show that its $2K$ integrals of the rows \eqref{rows} have a positive $K$-node quadrature, using the underlying generalized Gaussian principle \cite{ma,huybrechs}. We give the existence argument to avoid a hidden collision-dependent conditioning premise.

Scale all time knots by $s\in(0,1]$, using the corresponding rows $q_j^s$; set $q_j^0=x^j$. The expectation formula proves smooth convergence in $x$ as $s\downarrow0$, and $e^{-bT}\le q_0^s\le1$. Every prefix of the scaled system satisfies the same zero count for $s>0$ and at $s=0$ by the polynomial zero count.

At $s=0$, ordinary positive Gaussian quadrature with $K$ distinct interior nodes exists. Indeed the degree-$K-1$ polynomial moment Gram matrix is positive definite since $\nu$ has $K+1$ distinct positive atoms. Its monic degree-$K$ orthogonal polynomial $p_K$ has $K$ interior simple roots: otherwise the product of its interior sign-changing root factors is of degree less than $K$, and its product with $p_K$ has a fixed sign on the support hull and is nonzero at at least one of the $K+1$ atoms, contradicting orthogonality. Polynomial division by $p_K$ gives exact integration of polynomials up to degree $2K-1$ with Lagrange cardinal weights at the roots. Each weight equals the integral of the corresponding degree-$K-1$ cardinal polynomial squared, hence is positive.

At any parameter with positive quadrature weights and $K$ distinct interior nodes, the Jacobian of the $2K$ quadrature equations in weights and locations has columns of values and positive weights times first derivatives. A left nullvector would give a nonzero row combination with $2K$ zeros counted with multiplicities, contrary to the prefix zero-count. The implicit function theorem makes the set of such parameters relatively open.

The set is relatively closed. Along a convergent sequence of parameters, exactness in the $q_0^s$ row bounds the total quadrature mass by $e^{bT}\nu(I)$, so take a subsequential limit of its ordered nodes and weights. If degenerate, there are $m\le K$ distinct positive-mass nodes of which $e$ are endpoints, with $d=2m-e\le 2K-1$. (If $m=K$ and $e=0$ the limit is nondegenerate.) Choose a nonzero linear combination of the prefix $q_0^s,\ldots,q_d^s$ with double zeros at those interior support points and simple zeros at endpoint support points, $d$ homogeneous constraints on $d+1$ coefficients. By the zero-count these are all the zeros, with exactly these multiplicities. After an overall sign choice the function is nonnegative on $I$, strictly positive away from those support points. Its integral against the limiting quadrature is zero but its integral against $\nu$ strictly positive, as $\nu$ has $K+1$ positive atoms. This contradicts exactness of the limiting quadrature. The empty support case is ruled out by $q_0^s>0$. Thus the set is nonempty, relatively open and closed in $[0,1]$; the desired positive quadrature $\nu_N$ exists at $s=1$. This argument does not require a spacing-uniform lower bound on its location/weight Jacobian.

\subsection{Returning to physical signal and replay}
Set $\mu_N=x^{-r}\nu_N$. It is positive with exactly $K$ modes and mass at most $e^{bT}(b/a)^r$, within $M$ for $T_0\le\log(2)/b$. Matching all the rows gives matching time divided differences of orders $r,\ldots,n-1$ of the spectral parts. Their difference at the padded times is thus the restriction of a Newton interpolation polynomial of degree at most $r-1$. Assign it to $P_N$ (zero for $r=0$).

The simplex derivative bound gives magnitude at most $(1+M)b^j/j!$ for its Newton coefficient of order $j<r$. Each Newton product $\prod_{i<j}(t-t_i)$ has coefficient $\ell^1$ norm at most $2^j$ when $T\le1$. Therefore $\norm{P_N}_{\mathrm{coeff},1}\le B$. Every padded observation matches and an induction on the original policy's history yields the same actual sequence of replies, time choices and the same stopping event (also if there are repeated tags). The alternative was fixed before the policy history; the null is one fixed physical world depending on that deterministic policy, not on future new observations. This proves the lower exact threshold, including arbitrarily clustered tags. With unbounded finite mass and polynomial coefficients the same construction works at every finite positive horizon: the quadrature weights and compensating polynomial remain finite, though the bounds may depend on the horizon.

\section{Joint short-horizon and collision precision}
The exact menu count is not itself a quantitative noise tolerance. For the upper decision bound, choose $h=T/n$ and $R(x)=e^{-hx}$. For any null pad its node list to $K$ points $y_i\in I$, including repetitions if necessary, and use
\begin{equation}\label{ann}
 A(z)=(1-z)^r\prod_{i=1}^K(z-R(y_i))^2
     =\sum_{j=0}^n A_j z^j.
\end{equation}
The order $r$ zero at $z=1$ yields $\sum_j A_j(j)_\ell=0$ for $\ell<r$, with falling factorial $(j)_\ell$. These span degree-$<r$ polynomials, hence $\sum_j A_j P(jh)=0$ for every allowed drift. All null spectrum terms also vanish. The coefficient $\ell^1$ norm is at most $2^n$ since $R(y_i)\in(0,1)$.

There are $K+1$ disjoint open intervals of radius $\Delta/3$ at the alternative nodes, and only $K$ padded null nodes. At one center $x$, every distance $|x-y_i|\ge\Delta/3$. By the mean value theorem,
\[
 |R(x)-R(y_i)|\ge h e^{-bh}\Delta/3,
 \quad 1-R(x)\ge a h e^{-bh}.
\]
Every alternative spectral contribution to \eqref{ann} is nonnegative, and this atom has weight at least $w_*$. Consequently for any cross-class pair,
\begin{align}
 \max_{0\le j\le n}|Y_A(jh)-Y_N(jh)|
 &\ge 2^{-n}\sum_{j=0}^n A_j(Y_A(jh)-Y_N(jh))\notag\\
 &\ge 2^{-n} w_* (ahe^{-bh})^r(he^{-bh}\Delta/3)^{2K}.
 \label{sep}
\end{align}
This is at least $cT^n\Delta^{2K}$ uniformly for $T\le T_0$. The null-dependent polynomial is a certificate of separation from every legal null; it is not an additional observed quantity or a null-parameter oracle.

\subsection{A legal lower comparator on the entire window}
Take again \eqref{cluster}, and use the ordinary $K$-node Gaussian quadrature $\nu_G$ for $\nu=x^r\mu_A$, with monic orthogonal polynomial $p_K$ and nodes $y_i$. Set $\mu_N=x^{-r}\nu_G$, mass at most $(b/a)^r$, and choose
\[
 P_N(t)=\sum_{j=0}^{r-1}\frac{(-t)^j}{j!}
 \left(\int x^j\mu_A(\dd x)-\int x^j\mu_N(\dd x)\right).
\]
This polynomial matches the first $r$ Taylor coefficients of the spectral difference and obeys the coefficient cap $B$. For $r=0$ it is zero. The remaining contrast is the difference of integrals against $\nu$ and $\nu_G$ of
\[
 f_t(x)=x^{-r}\left(e^{-tx}-\sum_{j=0}^{r-1}\frac{(-tx)^j}{j!}\right).
\]
For $r=0$, $f_t=e^{-tx}$. For $r\ge1$ Taylor's integral remainder gives
\[
 f_t(x)=\frac{(-1)^r}{(r-1)!}\int_0^t (t-s)^{r-1}e^{-sx}\dd s.
\]
By differentiating $2K$ times in $x$ and evaluating the beta integral,
\[
 \norm{f_t^{(2K)}}_\infty\le \frac{(2K)!}{(2K+r)!}t^{2K+r},
\]
also true directly for $r=0$. Interpolate $f_t$ by the polynomial $H$ of degree at most $2K-1$ matching its value and first derivative at each Gauss node. The repeated-root Rolle remainder is bounded pointwise by
\[
 |f_t(x)-H(x)|\le \frac{t^n}{n!}\prod_{i=1}^K(x-y_i)^2.
\]
As $H$ integrates exactly by the quadrature and its error vanishes at the Gauss nodes,
\begin{align}
 |Y_A(t)-Y_N(t)|&\le \frac{t^n}{n!}\int p_K^2\dd\nu\notag\\
 &\le \frac{b^r(K!)^2}{(K+1)n!}t^n\Delta^{2K}.\label{alias}
\end{align}
For the second inequality use the minimizing property of the monic orthogonal polynomial in $L^2(\nu)$ and compare with the monic product over the first $K$ alternative cluster nodes. It vanishes at all those nodes and equals $K!\Delta^K$ at the last. This full-window pair retains the collision factor even for $\Delta$ smaller than every power of $T$, rather than incurring a larger additive Taylor truncation error. Both its nuisance polynomial and spectral weights stay within the same prior as the alternative.

Together \eqref{sep} and \eqref{alias} give the sharp precision order. For deterministic bounded errors less than half the minimum fixed-grid distance, model-feasible reading sets are disjoint. If the errors are at least half the uniform discrepancy of the fixed adversarial pair, the midpoint signal is admissible at every time for both worlds, so any deterministic adaptive policy regardless of the number of queries sees indistinguishable histories.

\section{Independent Gaussian observations}
For sufficiency, average independent readings at the $n+1$ physical grid tags, with at least one trial per tag and
\[
 m=\max\left\{1,\left\lceil C_1\frac{\sigma^2}{S^2}
       \log\frac{2(n+1)}{\alpha}\right\rceil\right\}
\]
trials for a sufficiently large fixed constant $C_1$. The Gaussian tail bound and union bound give maximum-entry error at most $cS/3$ with probability at least $1-\alpha$. Decide by the nearer model-image set in maximum-entry distance; the sets are compact under the finite caps. With unrestricted polynomial coefficients and the finite spectral cap, each set is still closed as a compact set plus a fixed finite-dimensional polynomial subspace. By \eqref{sep} the true class is strictly nearer on the good event. The total cost has the asserted upper order since $n$ is fixed.

For necessity use the fixed full-window pair \eqref{alias}. Condition on the private randomness or use the common conditional timing kernels of any randomized adaptive policy. For each chosen time the two Gaussian means differ by at most $CS$; the conditional relative entropy between the Gaussian readings is therefore at most $C^2S^2/(2\sigma^2)$. A stopped transcript may be padded with common dummy observations up to its hard cap $N$. The chain rule gives total relative entropy at most $NC^2S^2/(2\sigma^2)$. Any final binary decision with both error probabilities at most $\alpha$ entails relative entropy at least
\[
 (1-2\alpha)\log((1-\alpha)/\alpha)
   \ge c_2\log(1/\alpha)
\quad (0<\alpha\le1/4)
\]
by data processing. Zero observations cannot give both errors below $1/2$. This proves the matching lower order in \eqref{cost}, uniformly over all stated joint parameter paths, without an asymptotic normal approximation or a deterministic schedule restriction. No exact randomized noiseless cardinality lower bound follows from this argument.

\section{Implications and scope}
For $K=2$, certifying three positive modes against at most two with a calibrated but unknown-mass response requires five exact actual tags. An unknown constant baseline requires six, an affine one seven. Their sharp short-horizon absolute discrimination scales are respectively $T^4\Delta^4$, $T^5\Delta^4$ and $T^6\Delta^4$. For completeness, on a calibrated grid put $z_i=e^{-hx_i}$ and $m_j=\sum_i w_i z_i^j$. For three distinct modes the $3\times3$ Hankel matrix $(m_{j+k})_{j,k=0}^2$ equals $V\operatorname{diag}(w_i)V^{\mathsf T}$ with $V_{ji}=z_i^j$, so its determinant is $\prod_iw_i\prod_{i<k}(z_i-z_k)^2$. At fixed horizon this has order $\Delta^6$ for three tight nodes with fixed positive weights and gaps comparable to $\Delta$, whereas the optimal maximum-entry gap here has collision order $\Delta^4$. The determinant itself is not an optimal precision certificate.

Each additional polynomial coefficient costs one more deterministic exact time tag and one more short-horizon power in the achievable noise tolerance. At fixed positive additive Gaussian variance the order of the hard trial cost has an extra factor $T^{-2}$, with constants depending on the fixed model parameters and baseline degree. This is not an exact constant or an empirical detector estimate. Positivity of the rate band away from zero is essential: a zero-rate mode cannot be distinguished from a constant baseline, and the constants deteriorate as $a$ approaches zero. The proof does not address time-varying gain, arbitrary smooth drift, an unknown rate band, relative or correlated errors, or deciding particular microscopic scattering mechanisms.

\paragraph{Reproducibility.} Two independent standalone diagnostic scripts accompany the source. The first verifies rational nuisance annihilators, exact weighted Gaussian moment residuals, and 200-digit comparisons of actual full signals with independently small horizons and gaps. The second independently verifies finite-difference reduction, positive Hankel principal minors, orthogonal recurrence and one-mode aliases in twenty rational configurations. These are supplemental checks; the finite-precision comparisons do not certify arbitrary joint paths. The analytical proofs establish the uniform statements.
\paragraph{Data availability.} This is an analytical study; no experimental data were collected. The manuscript source and diagnostic scripts accompany the paper.
\paragraph{AI disclosure.} The author formulated the research questions and directed the research. The AI assistant carried out the research and drafted most of the manuscript under the author's direction. The author personally checked and understood some, but not all, parts of the work.

\end{document}